\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,array}
\usepackage[margin=1.08in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Computational Fact}
\newtheorem*{exchange}{Exchange lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{algorithm}[theorem]{Algorithm}
\numberwithin{equation}{section}
\newcommand{\DC}{\mathcal D_c}
\newcommand{\tr}{\operatorname{tree}}
\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\cc}{\mathcal C}
\allowdisplaybreaks[2]
\title{Induced trees and Hamiltonian paths\\in $2K_2$-free graphs}
\author{Pin-Chen Ye\\National Taiwan University}
\hypersetup{pdfauthor={Pin-Chen Ye}}
\date{}
\hypersetup{pdftitle={Induced trees and Hamiltonian paths in 2K2-free graphs}}
\begin{document}
\maketitle
\begin{abstract}
We prove that a connected $2K_2$-free graph $G$ has a Hamiltonian
path if every induced tree has at most $\kappa(G)+2$ vertices.
The proof separates the construction of a path cover from the problem
of joining its paths. For a maximum independent set $I$, suppose that
nonadjacent vertices outside $I$ have nested neighbourhoods in $I$.
We show that any spanning path cover with all ends outside $I$ can be
joined into a Hamiltonian path with the same endpoint constraint.
To obtain the cover we prove a split graph theorem with prescribed
endpoint class under a strict Hall condition. A separate argument
handles the cases in which the endpoint constraint is impossible.
The proof of the main theorem has been formalized in Lean 4, including the finite
verification of the parameter inequalities.
\end{abstract}

\section{Introduction and main results}\label{sec:1}
All graphs are finite, simple and undirected. A graph is traceable if
it has a Hamiltonian path. Write $\tr(G)$ for the maximum number of
vertices in an induced tree of $G$ and $\kappa(G)$ for vertex
connectivity, with $\kappa(K_n)=n-1$. Conjecture 199 of
\emph{Written on the Wall II} \cite{WOW} asks whether
$\tr(G)\le\kappa(G)+2$ implies traceability for every connected graph.
We establish the following case. Here $2K_2$ denotes two disjoint
edges, and exclusion is as an induced subgraph.

\begin{theorem}\label{thm:induced}
Every connected $2K_2$-free graph $G$ with
$\tr(G)\le\kappa(G)+2$ is traceable.
\end{theorem}

Split graphs are $2K_2$-free because two disjoint
edges each meet the clique, which supplies a cross edge.
Torcivia \cite{T} treated split graphs of connectivity at most eleven.
The split graph proof in \cite{Y} uses rotations of alternating
linear forests. We develop an endpoint version of that argument.
The distinction matters even for a path in a clique completion.
Deleting its added edges gives paths in the original graph, but an
end in the independent set may prevent us from joining them.

Fix a maximum independent set $I$ and put $K=V(G)\setminus I$.
For $z\in K$ call $N(z)\cap I$ its row. If two nonadjacent
vertices of $K$ have incomparable rows, one point from each
difference witnesses an induced $2K_2$. We use this local nesting
property in place of the forbidden subgraph condition.
The numerical hypotheses of the next theorem are stated in
Definition~\ref{def:rows}.
\begin{theorem}\label{thm:dc}
For every integer $c\ge1$, every graph in $\DC$ is traceable.
\end{theorem}

Section~\ref{sec:3} studies how to join paths and uses no numerical
bounds. Sections~\ref{sec:4}--\ref{sec:6} construct a cover using
only the incidences between $K$ and $I$. The two arguments come
together when $|K|>|I|$. At equality or below, every Hamiltonian
path must have at least one end in $I$. Section~\ref{sec:7} deals
with these cases directly. Small parameters and the finite check
are treated in the appendices.

\section{Rows, covers and closure}\label{sec:2}
\begin{definition}\label{def:rows}
For a nonempty graph with $V(G)=K\dot\cup I$ and $I$ independent,
put $k=|K|$, $m=|I|$, $s=k-m$ and $R_z=N_G(z)\cap I$ for $z\in K$.
We call the vertices of $I$ points and also refer to $z$ as a row
when the indexing vertex is intended. Write $N(S)=\bigcup_{y\in S}N_G(y)$
for $S\subseteq I$ and $d(y)=|N_G(y)|$ for a point.
For a positive integer $c$ the numerical conditions are
\begin{equation}\label{eq:numerical}
 d(y)\ge c,\qquad |R_z|\le c+1,\qquad |R_z\sd R_{z'}|\le c
 \quad(y\in I,\ z,z'\in K).
\end{equation}
The class $\DC$ consists of graphs admitting a partition as above
satisfying \eqref{eq:numerical} and the following two conditions.
\begin{description}
\item[(H)] For every independent $J\subseteq K$,
$|J|\le|\bigcup_{z\in J}R_z|$.
\item[(N)] If distinct $z,z'\in K$ are nonadjacent, then
$R_z\subseteq R_{z'}$ or $R_{z'}\subseteq R_z$.
\end{description}
We say that a vertex sees a point when they are adjacent.
\end{definition}

In particular (H) makes every row nonempty. Our strict Hall
condition is
\[
  \tag{SH} |N(S)|\ge |S|+1\qquad(\varnothing\ne S\subseteq I).
\]
We specify explicitly when we restrict this condition to proper
$S$ or to $S$ with proper neighbourhood. These restrictions differ.

\begin{lemma}\label{lem:reduction}
Condition (H) is equivalent to $I$ being a maximum independent set.
A graph satisfying the hypotheses of Theorem~\ref{thm:induced} of order at least two lies in
$\DC$ with $c=\kappa(G)$ for any choice of maximum $I$.
\end{lemma}
\begin{proof}
Replacing the row union of an independent $J$ by $J$ proves necessity.
Conversely any independent set meeting $K$ in $J$ can use only points
outside that union, so (H) bounds its order by $m$.
Now $c\ge1$ and minimum degree is at least $c$. A row and its points
induce a star. Two adjacent rows together with the points of their
symmetric difference induce a tree with two adjacent centres.
The tree bound gives the two row estimates in these cases.
For nonadjacent rows the induced $2K_2$ argument in the introduction
gives (N), so their distance is at most $(c+1)-1=c$.
\end{proof}

Write $B_G$ for the bipartite incidence graph and $G^+$ for the
graph obtained by making $K$ a clique. A path is $K$-ended if both
ends lie in $K$. An alternating path uses only incidences. A cover
is a vertex-disjoint family of paths spanning the specified vertex
set. Singletons are paths.

\begin{lemma}[Incidence closure]\label{lem:closure}
Let $iu$ be a missing incidence, $i\in I$, $u\in K$. If adding it
creates a spanning alternating path where none existed, then
$d(i)+|R_u|\le m$. When $m=k+1$ the bound is $m-1$.
The bound $m$ also holds if $K$ is a clique and the new object
is a $K$-ended Hamiltonian path. For a balanced bipartite graph
of part size $\ell\ge2$, a missing incidence creating a Hamiltonian
cycle has degree sum at most $\ell$.
\end{lemma}
\begin{proof}
Orient the new alternating path through $u,i$ in that order.
For every edge $y,z$ directed from a point to a row, at most one of
$uy,iz$ is present. Otherwise cutting that edge and $ui$ and
reversing the intervening segment gives an old spanning path.
This also holds for touching edges since $ui$ is missing.
Those directed edges form a matching. A first row adjacent to $i$
or a last point adjacent to $u$ would directly join the two pieces
after deleting $ui$. Thus all neighbours counted in the sum are
matched. The matching has size at most $m$, and at most $m-1$ if
both path ends are points, as they must be for $m=k+1$.

For the clique case orient the new path through $u,i$, and cut
there. Put the suffix before the prefix, joining the original
ends by a clique edge. This gives an old spanning path
$w_1=i,\ldots,w_{k+m}=u$. For each consecutive pair $w_j,w_{j+1}$,
the two adjacencies $iw_{j+1}$ and $uw_j$ cannot both hold:
they would close a spanning cycle by reversal. Such a cycle has
a clique edge since $k>m$, and breaking it gives the required path.
Summing the two indicators over $j$ gives
$d(i)+|R_u|+k-1\le k+m-1$.

Finally, deleting a new cycle edge in the balanced case gives an
old path from $i$ to $u$. On the $\ell$ directed point-to-row
edges of this path the same two indicators cannot both be one,
or reversal closes the cycle. They count all neighbours.
\end{proof}

A closure below is obtained by repeatedly adding incidences above
the relevant bound until none remain. The required path or cycle
exists in the closure exactly when it existed originally. We use
original row sizes and distances whenever invoking \eqref{eq:numerical}.

\begin{lemma}\label{lem:completion}
A $K$-ended cover with $b$ paths and $f$ edges internal to $K$ has
$b+f=s$. A $K$-ended Hamiltonian path in $G^+$ exists exactly when
$B_G$ admits a nonempty alternating $K$-ended cover.
\end{lemma}
\begin{proof}
Deleting the $f$ edges leaves $b+f$ alternating paths, each with
one more row than point. Conversely the clique joins the alternating
paths in any order.
\end{proof}

\begin{lemma}\label{lem:distance}
Under \eqref{eq:numerical},
\begin{equation}\label{eq:distance}
 \sum_y d(y)\le(c+1)k,\qquad
 \sum_y d(y)(k-d(y))=\sum_{\{z,z'\}\subseteq K}|R_z\sd R_{z'}|
 \le c\binom{k}{2}.
\end{equation}
Consequently $m\le c+1+(k-1)/2$ when $k>0$.
\end{lemma}
\begin{proof}
Count incidences and then unordered row pairs separated by a point.
Sum $ck\le cd(y)+d(y)(k-d(y))$, which follows from
$(d(y)-c)(k-d(y))\ge0$, and divide by $ck$.
\end{proof}

\section{Joining paths without a clique}\label{sec:3}

\begin{theorem}\label{thm:join}
Let $K,I$ be disjoint finite vertex sets with $I$ independent.
Assume (H) and (N) on these sets. If $G[K\cup I]$ admits a
nonempty $K$-ended cover, it has a $K$-ended Hamiltonian path.
\end{theorem}

We keep $I$ fixed throughout the induction. Although removing a
point can destroy (H), we may set points aside for later use if
we continue to compute rows in the original $I$. This distinction
is the reason for the following definition.

\begin{definition}\label{def:regular}
Reserve $X\subseteq I$, write $\tau=|X|$, and consider $K$-ended
covers of $G[K\cup(I\setminus X)]$, called covers off $X$.
Each path has two end slots, including a singleton whose slots
are at the same vertex. An end $z$ is \emph{small} if $R_z\subseteq X$
and \emph{full} if $X\subseteq R_z$. Equality gives both properties.
A family is \emph{regular} if every end is small or full and small
ends of different paths are nonadjacent. A \emph{clean} path in
such a family has no small end. An exceptional path is presented
with its full end first and its unrestricted end last.
\end{definition}

\begin{lemma}\label{lem:finish}
A cover off $X$ with $\tau+1$ paths suffices for the conclusion of
Theorem~\ref{thm:join} if it is regular or consists of a regular
family followed by one exceptional path. A regular cover with
$\tau+2$ paths has at least two clean paths.
\end{lemma}
\begin{proof}
Order the regular paths by increasing
$\mu(P)=\min\{|R_z\cap X|:z\text{ an end of }P\}$.
Orient them arbitrarily. If an exceptional path is used, reverse
it beforehand if necessary so its full end faces its predecessor.
For $1\le i\le\tau$ the $i$th minimum is at least $i$.
Otherwise choose a minimizing end on each of the first $i$ paths.
All are small and independent. By (N) their union is the largest
of their rows, of size below $i$, contrary to (H).
At gap $i$ the facing ends therefore have at least $i$ common
points of $X$: if both restricted rows are proper, nesting follows
from regularity and (N). Use a fresh common point at each gap in
order. For the last assertion select one small end per nonclean
path. By (H) these represent at most $\tau$ paths.
\end{proof}

\begin{lemma}\label{lem:init}
In a strong induction on $\Phi(K,\cc)=|K|+|\cc|$ for
Theorem~\ref{thm:join}, failure implies the existence of a regular
two-path cover off $\varnothing$.
\end{lemma}
\begin{proof}
A single path suffices. Choose ends $z,w$ on different paths.
If adjacent, join them and apply induction with one fewer path.
Otherwise assume $R_z\subseteq R_w$ by (N). Delete $z$, dropping
a singleton path altogether if necessary. If its path neighbour
is a row, keep the shortened path. If the neighbour is a point,
join it to $w$ by nesting. The cover stays nonempty and its size
does not increase. Both (H) and (N) persist on $K\setminus\{z\}$.
Induction gives a single path there. Restore $z$ as a singleton.
Since (H) forbids empty rows this two-path cover is regular.
\end{proof}

Suppose henceforth that the desired path does not exist. In a
regular cover off $X$ with $\tau+2$ paths, ends on different paths
are nonadjacent: joining them would give Lemma~\ref{lem:finish}.
Choose an end of minimum row size among clean paths. Write $P_0$
for its path, $S_0$ for its row and $S_1$ for the opposite row. Put
\[
 U=\begin{cases}S_0& S_0\subseteq S_1,\\
 S_0\cup S_1&\text{otherwise},\end{cases}
 \qquad Y=U\setminus X.
\]
The second case means incomparability by minimality. Every end
on another clean path contains $S_0$ and, in the incomparable
case, cannot be contained in $S_1$, so contains $U$.
Fix one such path $P_1$. Each point in the nonempty set $Y$
sees both slots of $P_1$ and at least one slot of $P_0$.

\begin{lemma}[Separation after cutting]\label{lem:separate}
After deleting $Y$ from the paths, ends on distinct pieces are
nonadjacent.
\end{lemma}
\begin{proof}
We work on the old paths off $X$, using the cut pieces to specify
the proposed join. First, if an old path containing a point of $Y$
has adjacent small ends, close it by their edge. Open the cycle
at an incidence of that point and attach the freed point to $P_1$.
The resulting path has one arbitrary row end and one full end.
Orient it with the full end first and apply Lemma~\ref{lem:finish}.
Thus small ends on any old path that can be split are nonadjacent.
Consequently any rearrangement by cuts at $Y$ and joins that
exposes only old end slots leaves a regular family.

Suppose ends $a,b$ of distinct pieces are adjacent. At either vertex
use an old end slot if possible. Otherwise cut one old path incidence
there to a point of $Y$, which exists by exposure. Write $\lambda$
for the number of cuts, at most two. Add $ab$. The cuts leave
$\lambda$ point slots to be filled, counting an isolated point twice.

\emph{No cycle.} If $a,b$ were separated by the chosen cuts, the
new edge creates no cycle. Each point slot initially has at least
$3-(2-\lambda)=\lambda+1$ neighbouring old row slots available.
Attach each in turn to an available such slot in another component.
At most $\lambda-1$ slots have previously been consumed by these
attachments and at most one row slot belongs to the component of
the current point end. Thus we can always proceed. We have made
$\lambda$ cuts and $\lambda+1$ joins. All exposed ends are old,
so Lemma~\ref{lem:finish} applies.

\emph{A cycle.} Otherwise $a,b$ are on the same old path $C$ and
the segment between them was not cut. It contains a point $y_0$
of $Y$ because deleting all of $Y$ separates them. The new edge
closes this segment into a cycle. Open it at an incidence of $y_0$
to obtain a path $Z$ from an arbitrary row to $y_0$.
Outside $Z$ there are exactly $\lambda$ tails of $C$, each with a
point end in $Y$ and an old outer row end. We give the joins explicitly.

\begin{enumerate}
\item If $C=P_0$ and there is no tail, join $Z$ to $P_1$.
With one tail, join $Z$ to $P_1$ and the other end of $P_1$
to the point of the tail. With two tails, some outer end of $C$
sees $y_0$. Attach $Z$ there, then link the point ends of the two
tails through $P_1$. The end opposite the arbitrary end is full.
\item If $C=P_1$, its two outer ends see all of $Y$. Starting at
$Z$, traverse the tails in any order, entering each at its outer
row and leaving at its point. Attach the last point, or $y_0$
when there are no tails, to a suitable end of $P_0$.
The opposite end of $P_0$ is full.
\item If $C$ is neither $P_0$ nor $P_1$, join $Z$ at $y_0$ to
a suitable end of $P_0$. Attach the tails by their point ends to
distinct slots of $P_1$. The opposite end of $P_0$ is full and
the path containing $P_1$ has only old exposed ends.
\end{enumerate}

In the first two cases two paths become one. In the third three
become two. In each case put the path with the arbitrary end last,
with its full end first. All other paths are regular, contradicting
Lemma~\ref{lem:finish}.
\end{proof}

Every point removed is internal with two row neighbours, since $I$
is independent. Thus deleting $Y$ leaves $|U|+2$ paths. If the two
rows $S_0,S_1$ are incomparable, their vertices are adjacent by (N)
and stay together by Lemma~\ref{lem:separate}. Both are now small.
Every end on another piece is comparable to both rows and therefore
lies inside their intersection or contains their union. This gives
regularity. If $U=S_0$, every end outside the piece of the chosen
vertex is comparable with $U$. Its opposite end is the only possible
exception.

\begin{lemma}[Second enlargement]\label{lem:recover}
If regularity fails after the first enlargement, a second strict
enlargement restores it, with two more paths than reserved points.
\end{lemma}
\begin{proof}
Rename $U$ as $X$ and let $W$ be the exceptional piece, with ends
$v,z$ where $R_v=X$ and $R_z$ is incomparable with $X$. Thus $vz$
is an edge. Write $Y=R_z\setminus X$. Count $W$ among the nonclean
paths using $v$. Since all ends across distinct paths are nonadjacent,
(H) again gives two other clean paths $P_1,P_2$. Each clean end
contains $X$ and is comparable to $R_z$, so contains $R_z$.

If $W$ contains a point of $Y$, close it by $vz$, open at that point
and attach the point to $P_1$. The remaining end of $P_1$ is full,
so Lemma~\ref{lem:finish} applies. Hence $W$ stays intact. If any
other path containing a point of $Y$ has adjacent small ends, close
and open it there and attach its point to $z$. This time $v$ is
the full end. These operations again exclude separation of adjacent
old small ends.

We prove separation after deleting $Y$. Suppose an edge joins ends
of different new pieces. If it meets $W$, its other endpoint $a$
was newly exposed. Cut one incidence $ay$ with $y\in Y$. For the
edge $av$ join the $a$-side to $v$ and $z$ to $y$. For $az$ join
the $a$-side to $z$ and attach $y$ to a clean path distinct from
the old path of $a$. In either case $z$ ceases to be exposed.

If the edge avoids $W$, make the cuts of Lemma~\ref{lem:separate}.
In the acyclic case use only old slots of $P_1,P_2$ for reattachment.
There are initially four per demand before charging the new edge,
so the greedy count applies with $W$ set aside. Put $W$ last with
$v$ first. In the cycle case open as before and attach the point
end of $Z$ to $z$. Attach the at most two tails to distinct slots
of a clean path different from the path that produced the cycle.
Now $v$ is opposite the arbitrary end. Each construction decreases
the count by one and satisfies Lemma~\ref{lem:finish}.

Thus separation holds. Both ends of $W$ are small for $X\cup R_z$.
Every other end is comparable to both rows and hence lies inside
their intersection or contains their union. Cutting the points of
$Y$ increases the path count by $|Y|$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:join}]
Use the induction of Lemma~\ref{lem:init}. Under failure we obtain
a regular cover with two more paths than reserved points. Choose
such a cover with largest reserve. Lemmas~\ref{lem:separate}
and~\ref{lem:recover} enlarge it strictly, a contradiction.
\end{proof}

\begin{corollary}\label{cor:endpoint}
Under (H) and (N), $G$ admits a $K$-ended Hamiltonian path if and
only if $G^+$ does. The equivalence also holds for adding any one
missing edge inside $K$.
\end{corollary}
\begin{proof}
Delete the internal edges from the path in the larger graph and
apply Theorem~\ref{thm:join}. The converse is immediate.
\end{proof}

\section{Split graphs with prescribed endpoint class}\label{sec:4}
\begin{theorem}\label{thm:split}
Let $c\ge3$ and let $K$ be a nonempty clique. If $I$ is independent
and \eqref{eq:numerical} and (SH) hold, then $G$ has a $K$-ended
Hamiltonian path.
\end{theorem}
The hypotheses allow empty rows. This is important when a point
is deleted. The proof occupies this section and the next two.

In the split closure of Lemma~\ref{lem:closure} call the full rows
\emph{hubs}, write $\eta$ for their number and call all other rows
ordinary. Each ordinary row misses a point of degree at least $c$,
so has size at most $m-c$. For $m\le c+2$ this size is at most two.
Write $o_y$ for the number of ordinary neighbours of $y$. Give $y$
weight $\omega_y=4,2,1,0$ according as $o_y=0,1,2,\ge3$, respectively.

\begin{lemma}\label{lem:hubs}
If ordinary rows have size at most two, the points can be covered
by disjoint alternating segments using only ordinary rows, with
$a_2$ segments having two point ends and $a_1$ having one, such that
\[
 4a_2+2a_1\le\sum_y\omega_y .
\]
A singleton point has two point ends. Segments with no point ends
are allowed.
\end{lemma}
\begin{proof}
Maintain that every used row has all its neighbours among the
covered points. Among unused vertices choose a longest alternating
path with both ends points, allowing a singleton. At each end call
an ordinary neighbour outside this path a candidate. It is unused
by the invariant. It has no other uncovered neighbour outside
the path, since otherwise we could extend the path by two vertices.
Every row inside the path already has two neighbours there.
Consequently we can extend at the ends by as many distinct
candidates as possible, preserving the invariant.

With two extensions no weight is required. With none, each distinct
end has at most one ordinary neighbour, namely its path neighbour,
so the two ends pay at least four together. A singleton then has
no ordinary neighbour and pays four. With one extension a singleton
has just one neighbour. For distinct ends either one has no candidate
and pays two or both have just the same single candidate, so each
pays at least one. This pays the required two. Continue until every
point has been covered. No point is charged twice.
\end{proof}

\begin{exchange}
Suppose (SH) holds, ordinary rows have size at most two, and a
family as above has $a_1=0<a_2$. Either $\eta\ge a_2+1$ or we
can decrease $a_2$ by one and obtain one or two one-point-ended
segments.
\end{exchange}
\begin{proof}
Let $S$ consist of all points on the $a_2$ segments. Together
they use $|S|-a_2$ rows. If these and the hubs contain $N(S)$,
(SH) gives the first conclusion. Otherwise choose $y\in S$ seeing
an ordinary row $u$ outside those segments. The row is unused
or is an end of a segment with two row ends: an internal row
would already see two other points. In the unused case take $u$
alone. Orient this row-ended segment to finish at $u$.
Split the segment containing $y$ immediately before $y$, starting
from either end. Attach the part beginning at $y$ to $u$. It now
has one point end, as does the preceding part if nonempty.
\end{proof}

\begin{proposition}\label{prop:base}
Theorem~\ref{thm:split} holds for $m\le c+2$.
\end{proposition}
\begin{proof}
The empty point set is immediate. We show that $\Omega=\sum_y\omega_y
\le4\eta+1$. Let $z$ count points with $o_y=0$ and $l$ those with
$o_y\le1$. We have $o_y\ge c-\eta$. If $o_y=c-\eta$, the original
degree bound forces $y$ to see every hub already in the original
graph. For $\eta>0$ there are thus at most $c+1$ such points.

If $\eta\ge m$ or $\eta\le c-3$ the bound is immediate. For
$\eta=c-2$ use $\Omega\le m\le c+2\le4\eta+1$.
For $\eta=c-1$ we have $z=0$, so
$\Omega\le m+l\le(c+2)+(c+1)\le4\eta+1$.
Otherwise $c\le\eta<m$. By (SH) applied to the points without
ordinary neighbours, $z\le\eta-1$. Hence
\[
 \Omega\le m+l+2z\le 2m+2\eta-2\le4\eta+2 .
\]
Failure requires equality throughout, so $m=c+2$, $\eta=c$,
$z=c-1$, and the other three points each have one ordinary
neighbour. By (SH) on $I$ these three rows are distinct singletons
in the closure.

Every original hub row contains the $c-1$ points without ordinary
neighbours. Fix a hub $u$. Its original row misses a point $y$ since
$m=c+2$. In the original graph $y$ has at most $c-1$ hub neighbours,
so its degree forces the incidence with its unique ordinary neighbour
$r$ to be original. Thus $R_r=\{y\}$ already before closure and
$|R_u|+1=|R_u\sd R_r|\le c$. Every original hub row therefore
consists exactly of the common $c-1$ points. This leaves each
of the other three with degree at most one, a contradiction.

By Lemma~\ref{lem:hubs}, $4a_2+2a_1\le4\eta+1$. With $a_1>0$
we need $a_2+\lceil a_1/2\rceil\le\eta$ hubs. Pair the single
point ends, leaving at most one unpaired. Insert all two-point-ended
segments between the first pair, joining consecutive point ends
through fresh hubs. If there is only one single end, place these
segments after it. Terminate any unpaired chain with a hub.
If $a_1=0<a_2$, chaining the $a_2$ segments with hubs also at
both ends costs $a_2+1$. When this exceeds $\eta$, the exchange
lemma reduces the cost to $a_2\le\eta$. If both counts vanish no
hub is needed. Add unused rows as singletons and concatenate in
the clique. Closure gives the desired path in the original graph.
\end{proof}

\begin{lemma}\label{lem:lower}
Any counterexample with $m\ge c+3$ satisfies $a=k-2c\ge-s$.
A minimum-order counterexample for fixed $c$ has $m\ge c+3$ and
admits a $K$-ended spanning path after deletion of any point.
\end{lemma}
\begin{proof}
The second assertion follows from Proposition~\ref{prop:base}
and inheritance of the hypotheses. For the first, suppose
$\delta=2c-k\ge s+1$. By (SH), $s\ge1$. A complete incidence
graph would give a path by alternation and appending spare rows.
In the incomplete split closure take a nonuniversal point of least
degree $\rho$ and put $M=m-\rho$. Every nonuniversal row has size
at most $M$. If $M\le0$, all nonempty rows are universal, so
(SH) on $I$ gives at least $m+1$ hubs, sufficient for a path.
Thus $1\le M\le m-c$.

If $M=1$, all ordinary rows have size at most one. For
$\eta\le m-3$ each point has two private rows, giving disjoint
three-vertex paths. For $\eta=m-2$ give each point a private row
and pair the resulting point ends using $\lceil m/2\rceil\le\eta$
hubs. For $\eta=m-1$, (SH) on $I$ supplies an ordinary incidence
at some $y$. On $I\setminus\{y\}$ it gives a second ordinary
incidence, necessarily at another row. Start and end with these
two incidences and separate all $m$ points by the $m-1$ hubs.
These cases exhaust $\eta\le\rho$. Append or join all unused rows
in the clique.

Suppose $M\ge2$. The $s+M$ rows missing the chosen point have
size at most $M$. The slack in the original incidence count is
\[
 f(M)=\rho(c+1)+(s+M)M-cm=m+M(s-c-1+M).
\]
It is at least two. Indeed, if all those rows originally have
size below $M$ we save at least $s+M$. Otherwise a row attaining
$M$ also has closure size $M$. Its $\rho$ missing points have
closure degree exactly $\rho$. If all $\rho$ neighbours of the
chosen point were hubs, these missing points would have only
those neighbours, violating (SH). Thus one of the $\rho$ rows
also has size at most $M$, saving $c+1-M\ge1+\delta+s$.
But
\[
 f(M)-f(2)=-(M-2)(m-c-M+\delta-1)\le0,\qquad
 f(2)=s+2-\delta\le1 .
\]
This contradiction uses no minimality assumption.
\end{proof}

\section{Rotations and cross distances}\label{sec:5}

Fix a minimum-order counterexample to Theorem~\ref{thm:split} for
a fixed $c\ge3$. Choose a point $x$ of maximum degree. We adapt
the two extremal choices of \cite{Y} to paths whose ends are rows.
An allowed forest covers $G-x$ by alternating $K$-ended paths
called blocks. Lemmas~\ref{lem:completion} and~\ref{lem:lower}
give such a forest with $s+1$ blocks. Ends are rows of forest
degree at most one.

\begin{lemma}\label{lem:orbit}
In any allowed forest the ends seeing $x$ occur on at most one
block. If possible, protect a shortest block $P$ with such an end
over all allowed forests and set $h=1$. Otherwise protect nothing
and set $h=0$. In one orbit under rotations outside $P$, write
$A$ for the union of attainable outside ends and put
\[
 B=K\setminus A,\quad Q=\{y\in I:N(y)\subseteq B\},\qquad
 (e,p,q)=(|A|,|B|,|Q|).
\]
Then $x\in Q$, $1\le q<p$, and $c\le d(y)\le d(x)\le p$ for all
points. All points of $P$ belong to $Q$. Forest incidences at $B$
are fixed throughout the orbit.
\end{lemma}
\begin{proof}
If two blocks have ends seeing $x$, join them through $x$ and
concatenate the rest in the clique. This proves the first assertion.
A rotation replaces a forest edge $yu$ by an unused incidence
$yz$ to an end $z$. In the same block take $u$ toward $z$,
and in different blocks either forest neighbour of $y$ may be
used. Cutting first puts $y,z$ in different components. The result
is again an allowed forest and $u$ is exposed. For the orbit we
use only rotations on unprotected blocks, starting with any forest
retaining $P$ if protected. Both rows changed are attainable outside
ends, proving the assertion about $B$.

At least one outside block remains, and no outside end sees $x$.
Thus $x\in Q$, and (SH) gives $q<p$. The degree bounds follow
by choice of $x$. If a point on $P$ saw an attainable outside
end, rotate that point to this end, cutting toward the distinguished
end of $P$ seeing $x$. The retained prefix would be a shorter
block with that end. Here we may leave the orbit, since minimality of $P$ holds over
all allowed forests.
\end{proof}

\begin{lemma}\label{lem:caps}
Each point outside $Q$ has one or two forest neighbours in $A$.
Call these points caps and doubles, respectively. With $2n$ caps,
$t$ doubles and $r$ outside blocks,
\begin{equation}\label{eq:blocks}
 r=s+1-h,\quad n=p-q+1-h,\quad m=q+2n+t,\quad e=n+t+r.
\end{equation}
Every cap sees at most one outside end in any member of the orbit.
Some member has all outside blocks nontrivial.
\end{lemma}
\begin{proof}
For a point outside $Q$, expose an adjacent outside end. If their
edge is unused, rotate onto it. The number of forest neighbours in
$A$ is invariant since all incidences at $B$ are fixed, so it is
positive throughout. The degree sum at $B$ is $2p-2h$: only the
protected block contributes a deficit, two even for a singleton.
The $q-1$ points of $Q$ other than $x$ contribute $2(q-1)$,
leaving one contribution per cap. This proves the formula for $n$.
The other identities follow by counting points and using $e=k-p$.

A cap has one forest neighbour in $B$ and one in $A$. An adjacent
outside end in another block or toward the $B$ neighbour would
allow a rotation cutting at that neighbour, exposing a row of $B$.
Only the one end toward the $A$ neighbour is possible.

Maximize the number of nontrivial outside blocks. If a singleton
$z$ remains, every point seeing it is outside $P$ and differs
from $x$. Both forest neighbours of each such point must be ends,
since rotating onto $z$ and cutting at an internal neighbour would
increase the count. Thus each such point occupies a one-point
block. Either of its two rows can be exchanged with $z$ without
changing the count.

Allow only these exchanges from the chosen maximizer. Let $U$ be
all rows attainable as outside singletons and let $Y$ be their
row union. We claim that $U\cup Y$ is a union of whole starting
blocks. In the singleton and one-point positions, every changed
entry has both original and current values in $U$, by induction
on exchanges. The point in each one-point position stays fixed.
For any $y\in Y$, reach a state with an adjacent singleton. Both
ends at $y$ can be exchanged with it, so both were in $U$ even
initially. Conversely, an initially nonsingleton row first becomes
a singleton by leaving the position of some point in $Y$.
This proves the claim, also when $Y$ is empty.

Delete this union. No remaining point loses a neighbour, so (SH)
and the numerical bounds persist. The remainder contains $x$
and its neighbours. Minimality gives a $K$-ended path there.
Append the removed blocks by clique edges, a contradiction.
\end{proof}

Use the following parameters for the rest of the split proof:
\[
\begin{aligned}
 a&=k-2c,& v&=p-q,& u&=t+2(1-h),& j&=p-c,\\
 D&=k-2s,& g&=m-p=e-s=v+u,& L&=\max(0,c-e).
\end{aligned}
\]
In particular $m-q=2v+u=2g-u$. Lemma~\ref{lem:caps} gives
$e\ge2r\ge2s$, so $d(y)\le p\le D\le m$.

\begin{lemma}\label{lem:capacity}
We have $a\le2s$ and
\begin{equation}\label{eq:caps}
 c(m-t)\le(c+1)(k-2r)+2n,\qquad
 \sum_y d(y)\le(c+1)(k-2r)+2n+2rt .
\end{equation}
In particular
\[
 (c+1)D\ge cp+(c-2)v,\qquad
 (c-1)(s-u)\le4c-1,\qquad cpg\le pk+2cev.
\]
Writing $E=\sum_{y\notin Q}(d(y)-c)$, we have
\begin{equation}\label{eq:excess}
 0\le E\le F=\min\{p-cg+e(2v+u),\
 (c+1)D+2v+2su-cm,\ (2v+u)j\}.
\end{equation}
\end{lemma}
\begin{proof}
The total degree excess over $c$ is at most $W=k+cs$.
For $c\le d\le m$,
$d(k-d)=c(k-c)+(d-c)(k-c-d)\ge c(k-c)-\max(0,c-s)(d-c)$.
Summing and applying Lemma~\ref{lem:distance} gives
\[
 0\ge 2mc(k-c)-2\max(0,c-s)W-ck(k-1)
 =ck(a-2s-1)+2W\min(c,s).
\]
The last term is positive, so $a\le2s$.

Choose the member with $2r$ distinct outside ends. These see
nothing in $Q$, at most $2n$ cap incidences together and at most
$2rt$ incidences to doubles. This proves \eqref{eq:caps}.
Substitution of \eqref{eq:blocks} into the first bound gives
$(c+1)D\ge cp+(c-2)v+4c(1-h)$.
Also $c(s-t)\le k-2r+2n\le4c+s-q-t$ by $a\le2s$.
Use $u\ge t$ and $q\ge1$.

Comparing an $A$ row to a $B$ row containing $z$ points of $Q$
bounds its size by $(c-z)+(c+1-z)$, counting the difference and
intersection separately. Averaging over $B$ gives at most
$1+2cv/p$ since the points of $Q$ supply at least $cq$ incidences.
Thus $cm\le(c+1)p+e(1+2cv/p)$, as claimed.

For the first bound on $E$, count at most $c+1$ per $B$ row
and $m-q$ per $A$ row and subtract $cm$. The second follows
from the total in \eqref{eq:caps}. For $h=1$ it is exact as an
expression for that upper bound minus $cm$. For $h=0$ it exceeds
it by $2c+4s+4-2u\ge0$ since $u\le m-c\le c+s$.
The third follows from $d(y)\le p$. Only the finite check
requires the second bound.
\end{proof}

\begin{lemma}[Cross distances]\label{lem:cross}
Suppose $A,B$ partition $K$, $Q=\{y:N(y)\subseteq B\}$,
$d(y)\le p$ and $m-q=2v+u$, with the notation above. Under
\eqref{eq:numerical},
\begin{equation}\label{eq:cross}
 (2v+u)(4ej-a^2)+4ceu\le4LE .
\end{equation}
For $e\le c$ this implies
\begin{equation}\label{eq:cancel}
 (c-e)(cg-p)+ceu\le(2g-u)(a^2/4-ea).
\end{equation}
\end{lemma}
\begin{proof}
Put $w=e-p$. A point with degrees $\alpha,\beta$ into $B,A$
respectively and $d=\alpha+\beta$ contributes to the distance
sum on $B\times A$ exactly
\[
 e\alpha+p\beta-2\alpha\beta
 =\tfrac12 d(k-d)-\tfrac18 w^2+
 \tfrac12(\alpha-\beta+w/2)^2.
\]
Points of $Q$ contribute at least $ceq$ in total. For the others
use $d(k-d)\ge c(k-c)-L(d-c)$ since $d\le p$.
The upper bound $cpe$ on the distance sum gives
\[
 8cev\ge (2v+u)(4c(k-c)-w^2)-4LE .
\]
Now $4c(k-c)-w^2=4ce+4ej-a^2$, giving \eqref{eq:cross}.
The first upper bound of \eqref{eq:excess} uses only row sizes
and the definition of $Q$. Insert it with $L=c-e$ and
$j=c-e+a$ and cancel the terms in $e(c-e)(2v+u)$.
This proves \eqref{eq:cancel} independently of the forest.
\end{proof}

\section{Eliminating the split parameters}\label{sec:6}

\begin{lemma}\label{lem:range}
We have $g\ge2$ and $k\le c^2$. If $a\ge0$, then
\[
 e\ge c,\qquad 4ej\le a^2,\qquad D(k-c)\le k(c-1),
 \qquad 2s\ge k(a+1)/(c+a).
\]
\end{lemma}
\begin{proof}
If $g=1$, then $v=1,u=0,h=1,n=1,t=0$ and
$e=s+1\ge2s$, so $s=1$. Both $A$ rows are outside ends.
Each of the two caps sees at most
one of them. Thus for any $B$ row the sum of its two distances
to $A$ is at least twice its size on $Q$ plus two: on each
cap coordinate the two $A$ entries differ. Hence every $B$ row
has at most $c-1$ entries on $Q$. This forces
$c(p-1)\le(c-1)p$, impossible since $p=m-1\ge c+2$.

For $a\ge0$, $a\le2s\le e$ and $p=2c+a-e\le2c$.
If $e<c$, \eqref{eq:cancel} gives
\[
 (c-e)(cg-p)+ceu+(2g-u)a(e-a/4)\le0.
\]
All three terms are nonnegative. Thus $a=0$ and $cg=p$,
impossible since then $p=2c-e<2c$. Now $L=0$ and
\eqref{eq:cross} gives $4ej\le a^2$. As $d(y)\le p\le k-c$,
Lemma~\ref{lem:distance} gives $2m(k-c)\le k(k-1)$.
This is equivalent to both remaining inequalities.
Since $D\ge p\ge c$, it implies $k\le c^2$, also immediate
when $a<0$.
\end{proof}

\begin{lemma}\label{lem:hadamard}
The case $j=u=0$ is impossible.
\end{lemma}
\begin{proof}
Here $p=c$, $h=1$, $t=0$, $n=p-q=g$ and $m=c+n$.
Thus $n\ge3$ by Lemma~\ref{lem:lower}. Every point of $Q$
sees exactly $B$. In particular $N(x)=B$, and maximality of
$d(x)$ forces all point degrees to equal $c$.

Fix an end $b$ of $P$. No cap sees $b$. Otherwise rotate the cap
onto $b$ and cut at its $B$ neighbour. That neighbour and the
opposite end of $P$ (still $b$ for a singleton) would be ends
on distinct blocks both seeing $x$. Since $t=0$, we have $R_b=Q$.
Every other $B$ row sees at most $c+1-q=n+1$ caps. An $A$ row
sees at most $c-q=n$ by comparison with $b$, as it misses $Q$
and there are no doubles. Count the $2n$ caps using the improved
bound on the $2s$ outside ends:
\[
 2cn\le(c-1)(n+1)+n(n-s)+2n,\qquad n(q+s-2)\le q-1.
\]
Since $n\ge3$ and $q,s\ge1$, necessarily $q=s=1$.
Thus $k=2c$ and $m=2c-1$.

The distance sum in \eqref{eq:distance} now attains its upper
bound, so every two distinct rows are at distance $c$. Comparison
with $R_b=\{x\}$ gives size $c+1$ on $B\setminus\{b\}$ and $c-1$
on $A$. For $y\ne x$ put $a_y=|N(y)\cap B|$. Counting pairs inside
$B$ separated by these points yields
\[
 \sum_{y\ne x}a_y(c-a_y)=c\binom c2,\qquad
 \sum_{y\ne x}(2a_y-c)^2=(2c-2)c^2-4c\binom c2=0.
\]
Hence every $a_y=c/2$.

In the split closure a degree sum of $m+1=2c$ suffices.
First fill the rows of $B\setminus\{b\}$. Every $y\ne x$ gains
$c-1-c/2>0$ neighbours, thus at least one. Now fill every missing
incidence between these points and $A$, then the missing incidences
at $x$ since the $A$ rows have size $m-1$. All rows except $b$
are universal. Starting with $b,x$, alternate through all remaining
rows and points, ending in $K$. This contradicts closure.
\end{proof}

\begin{fact}\label{fact:finite}
For $3\le c\le31$, the necessary inequalities in
Appendix~\ref{sec:B} imply $j=u=0$.
\end{fact}
\begin{proof}
Algorithm~\ref{alg:scan} checks all integer tuples in the indicated
bounds. Its universal implication is also verified by kernel
reduction in Lean, as detailed in Section~\ref{sec:8}.
\end{proof}

\begin{proposition}\label{prop:large}
For $c\ge32$ the necessary conditions above are inconsistent.
\end{proposition}
\begin{proof}
Throughout, $(c-1)(s-u)\le4c-1$ implies $s-u\le4$ by integrality.

\emph{Case $a\ge0$.}
Lemma~\ref{lem:range} and $e\ge a$ give $j\le a/4$ and
$e=c+a-j\ge c+3a/4$. The capacity and range bounds imply
\[
 (c-2)v\le(c+1)D-c^2
 \le -1+\frac{c(c^2-1)}{c+a},\qquad
 v\le\frac{c}{c-2}\frac{c^2}{c+a}.
\]
If $a\ge4c$, then $k/e\le3/2$. As $g=e-s\ge e/2$,
the row comparison $cpg\le pk+2cev$ gives
\[
 v\ge p(1/4-k/(2ce))\ge c/4-3/4>c^2/(5(c-2)),
\]
a contradiction. Thus $a<4c$.

Since $c+a=e+j$ and $a^2\le4e(c+a)$, we have
$a^2/e-4j\le a^2/(c+a)$. Use \eqref{eq:cross} with $L=0$ to get
\[
 u[4c(c+a)-a^2]\le2va^2 .
\]
The bracket is at least $4c^2$, whence
\[
 u\le\frac{c}{c-2}\frac{a^2}{2(c+a)}
 \le\frac{32a}{75},\qquad s\ge\frac{3(a+1)}5 .
\]
Indeed $a/(c+a)\le4/5$ and $c/(c-2)\le32/30$, the latter
sharp at $c=32$. For $s$ use Lemma~\ref{lem:range} with $a\le4c$.
Combining with $s-u\le4$ gives $13a\le255$, so $a\le19$.

Now $2v+u\le2e$ and \eqref{eq:cross} give $64u\le2cu\le a^2$.
Also $(2c+a)/(2(c+a))\ge11/14$ for $a\le19$ and $c\ge32$.
Thus $11(a+1)/14-a^2/64\le4$. The concave left side exceeds
four at both $5$ and $19$, so $a\le4$. Consequently $64u\le16$
and $4ej\le16$ force $u=j=0$, contradicting Lemma~\ref{lem:hadamard}.

\emph{Case $a<0$.}
Put $\delta=-a$. Then $1\le\delta\le s\le e/2$,
$L=c-e=\delta+j>0$ and $p<2c$. Also
$c+3\le m=2c-\delta-s$ gives $c\ge2\delta$.
Use $E\le(2v+u)j$ in \eqref{eq:cross}, and use \eqref{eq:cancel}:
\[
\begin{aligned}
 (2g-u)[4j(e-L)-\delta^2]+4ceu&\le0,\\
 L(cg-p)+ceu&\le(2g-u)(e\delta+\delta^2/4).
\end{aligned}
\]

If $L\le e$, the first inequality gives
$u\le\delta^2/(2c)\le s/4$. Hence $s\le5$ and $u\le25/64<1$.
If $j\ge1$, then $4(e-L)\le25$, so $e-L\le6$ and
$2L\ge c-6\ge26$. Also $4g\ge2e\ge c$, whence $p<2c\le8g$.
Divide the second inequality by $g$ to get
$L(c-8)\le10e+13\le10L+73$, impossible as $L\ge13$.
Again $j=u=0$, contradicting Lemma~\ref{lem:hadamard}.

If $L>e$, then $\delta\le e/2<c/4$. Using
$cg-p=c(g-2)+e+\delta$ in the second inequality gives
\[
 c(g-2)<(9/4)g\delta<(9/16)gc .
\]
Thus $g\le4$. Since $\delta\le s\le g$, the same inequality
gives $c(g-2)<9g$, forcing $g=2$. Now
$L(e+\delta)\le4e\delta+\delta^2\le4\delta(e+\delta)$,
so $L\le4\delta\le8$, contrary to $L>c/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:split}]
A minimal counterexample supplies the parameters of Sections
\ref{sec:4} and~\ref{sec:5}. For $3\le c\le31$,
Computational Fact~\ref{fact:finite} contradicts
Lemma~\ref{lem:hadamard}. Proposition~\ref{prop:large}
covers all larger $c$.
\end{proof}

\section{The three surplus cases}\label{sec:7}

We return to $G\in\DC$ and assume $c\ge3$. We first separate
the equality case of a Hall inequality. This is the only point in
the reduction before the surplus split where a clique of leftover
rows is needed.

\begin{lemma}\label{lem:hall}
If $\varnothing\ne S\subseteq I$ and $A=N(S)\ne K$, then
$|A|\ge |S|$. Equality implies traceability.
\end{lemma}
\begin{proof}
Comparison with any row outside $A$ gives $|R_z\cap S|\le c$
for $z\in A$. Hence $c|S|\le\sum_{y\in S}d(y)\le c|A|$.
In equality the incidence graph between $A$ and $S$ is $c$-regular
on parts of size $\ell=|S|$. Its $c$ entries per row exhaust the
distance to every outside row. All rows therefore agree off $S$.
Since outside rows are nonempty and rows of $A$ have size at
most $c+1$, positive point degrees imply $I\setminus S=\{y\}$
for a point seeing all of $K$. All outside rows are $\{y\}$
and form a clique by (H) on pairs.

Fix a row in $A$. Summing its distances to the other rows in $A$
gives $c(\ell-c)+(\ell-c)c\le c(\ell-1)$, by counting disagreements
on its $c$ entries in $S$ and on the other entries. Thus
$\ell\le2c-1$. Since $2c\ge\ell+1$, the cycle part of
Lemma~\ref{lem:closure} gives a spanning cycle on $A\cup S$:
all missing incidences can be added. Break the cycle to end at
a row and append $y$ followed by the outside clique.
This uses (H) only for singletons and pairs, and does not use (N).
\end{proof}

Henceforth assume strict Hall for every nonempty set with proper
neighbourhood. The need to join paths without a clique is now
confined to positive surplus.

\begin{proposition}\label{prop:positive}
Under (SH), a graph in $\DC$ with $c\ge3$ has a $K$-ended
Hamiltonian path. This applies for $s\ge1$ after the preceding
equality case.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:split} applies to $G^+$ and
Corollary~\ref{cor:endpoint} transfers the path conclusion to $G$.
When $k>m$, any set seeing all of $K$ automatically satisfies (SH).
\end{proof}

\begin{proposition}\label{prop:negative}
Under \eqref{eq:numerical}, if $k<m$ then $m=k+1$ and there is
a spanning alternating path with both ends in $I$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:distance} gives $k<2c$, since otherwise
$m\le c+1+(k-1)/2$ implies $m\le k$ by integrality.
Then $cm\le(c+1)k$ gives $m<k+2$.

Suppose no spanning alternating path exists. In the alternating
path closure of Lemma~\ref{lem:closure} choose any point missing
a row, since the complete graph of incidences admits such a path.
Write its closure degree as $\rho$, and $M=k-\rho$.
The $M$ rows missing it have size at most $m-1-\rho=M$.
Consequently $1\le M\le k-c$, already impossible if $k=c$.
For $c<k<2c$ the original incidence count implies
\[
 0\le M^2+\rho(c+1)-cm=M^2-(c+1)M+k-c .
\]
The right side is convex with endpoint values $k-2c$ and
$(k-c)(k-2c)$ on $[1,k-c]$, both negative.
\end{proof}

For $k=m$, strict Hall for sets with proper neighbourhood gives
strict Hall for all nonempty proper point sets. Below we assume
only this latter condition and \eqref{eq:numerical}, with $c\ge3$.
The argument takes place in the incidence graph.

\begin{lemma}\label{lem:balanced-orbit}
Suppose $k=m$ and there is no spanning alternating path.
Then $c+3\le k\le2c$. In the rotation orbit off a maximum-degree
point the notation of Section~\ref{sec:5} satisfies
\[
 n=p-q+1,\qquad k=q+2n+t,\qquad e=n+t+1\ge3,\qquad 1\le q<p .
\]
\end{lemma}
\begin{proof}
Choose $x$ of maximum degree. Apply Theorem~\ref{thm:split} to
the clique completion off $x$, using strict Hall for proper sets.
The parts now differ by one. Lemma~\ref{lem:completion} implies
that the path is alternating, so it lies in the original incidence
graph. Rotate this single path as in Lemma~\ref{lem:orbit}.
Let $A$ be the attainable ends, $B=K\setminus A$, and define
$Q,e,p,q$ as there. No end sees $x$, since we could append $x$.
Thus $x\in Q$ and $d(y)\le d(x)\le p\le k-2$, the last inequality
following from the two distinct ends of the path.

The function $(c-1)d+d(k-d)$ takes its minimum $c(k-1)$ on
$[c,k-1]$ at both ends. Lemma~\ref{lem:distance} gives
\[
 kc(k-1)\le (c-1)(c+1)k+ck(k-1)/2 ,
\]
so $k\le2c$ by integrality. Incidences at $B$ are fixed and
every point off $Q$ has a path neighbour in $A$ by the same
rotation as in Lemma~\ref{lem:caps}. The degree sum on $B$ is
$2p=2(q-1)+2n$, where $2n$ counts caps. Counting the remaining
$t$ doubles gives the displayed identities. If $Q=I$ they give
$n=t=0$ and $e=1$, contrary to $e\ge2$. Thus strict Hall applies
to $Q$, giving $1\le q<p$, $n\ge2$ and $e\ge3$.
Now $k=p+e\ge c+3$.
\end{proof}

\begin{proposition}\label{prop:balanced}
For $k=m$, \eqref{eq:numerical} and strict Hall on nonempty
proper point sets imply a spanning alternating path.
\end{proposition}
\begin{proof}
Suppose otherwise. Put $\delta=2c-k\ge0$. In the alternating
path closure choose a nonuniversal point of minimum degree $\rho$
and let $M=k-\rho$. Every nonuniversal row has size at most $M$.
For every $y$, strict Hall on $I\setminus\{y\}$ gives neighbourhood
$K$, so every row contains at least two points. Thus $2\le M\le k-c$.

If $\delta\ge2$, the incidence slack
$f(M)=M^2-(c+1)M+k$ is at least two. Indeed, if all $M$ rows
missing the chosen point have original size below $M$, we save
at least $M$. Otherwise a row attaining $M$ misses $\rho$ points
of degree exactly $\rho$ in the closure. The $\rho$ neighbours
of the chosen point cannot all be universal by strict Hall on
those $\rho$ points. Hence another row has size at most $M$,
saving $c+1-M\ge\delta+1$. But $f(2)=2-\delta\le0$, and
$f(k-c)=\delta-(\delta-1)(k-c)\le0$ as $k-c\ge2$.
Convexity proves $\delta\le1$.

Return to the original orbit. With $v=p-q$, $u=t+2$, $j=p-c$
we have $g=e=v+u$, $a=-\delta$ and $L=c-e=\delta+j$.
Apply \eqref{eq:cancel}, which uses only the first excess upper
bound and does not require a lower bound on $E$. This gives
\begin{equation}\label{eq:balanced}
 L(ce-p)+ceu\le(2e-u)(e\delta+\delta^2/4)
 \le(2e-2)(e+1/4)<2e^2\le2ce .
\end{equation}
But $p\le2c$, $e\ge3$ and $u\ge2$ make the left side at least
$2ce$, a contradiction.
\end{proof}

\section{Conclusions and formal verification}\label{sec:8}

\begin{proof}[Proof of Theorem~\ref{thm:dc}]
For $c=1,2$ use Proposition~\ref{prop:small} below. For $c\ge3$
apply Lemma~\ref{lem:hall}. Unless equality already gives a path,
Propositions~\ref{prop:positive}, \ref{prop:negative}
and~\ref{prop:balanced} cover the three possible signs of $s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:induced}]
A singleton has a spanning path. Otherwise take $c=\kappa(G)$
and a maximum independent set. Lemma~\ref{lem:reduction} and
Theorem~\ref{thm:dc} give the result.
\end{proof}

\begin{corollary}\label{cor:fstar}
If $G\in\DC$ satisfies (SH) and $m\ge c+2$, it has a $K$-ended
Hamiltonian path. For $c\ge3$ the size restriction can be dropped.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:positive} and Proposition~\ref{prop:small-ends}.
\end{proof}

For $c=2$ the size restriction has content. Take three points
and a clique with the three singleton rows and one full row.
This satisfies (SH), (H), (N) and the numerical conditions.
Every point would require the full row as a path neighbour in a
$K$-ended spanning path, exceeding its capacity two.

\subsection*{Formalization in Lean 4}
The source repository is available at\par
\noindent\url{https://github.com/derek1403/wowii-199-2k2-free}.\par
The project \texttt{W199} uses Lean 4.33.1 and Mathlib
at revision\par
\noindent\texttt{0df444a360eaa60ab8c11dca51a86af692955474}.
The definitions of largest induced tree order and vertex connectivity
in \texttt{Defs} follow the formal statement of Conjecture 199
\cite{FC}. The final statement adds the $2K_2$-free hypothesis and
allows a singleton. Its hypothesis uses truncated subtraction in
$\mathbb N$, namely $\operatorname{tree}(G)-2\le\kappa(G)$.
Its conclusion supplies a walk satisfying \texttt{IsHamiltonian}.

\begin{center}
\small
\begin{tabular}{@{}p{.27\linewidth}>{\raggedright\arraybackslash}p{.67\linewidth}@{}}
\hline
Result & Modules under \texttt{W199/} and principal declarations\\
\hline
Reduction and completion & \texttt{Defs}, \texttt{Basic}, \texttt{Reduction}, \texttt{Completion}, \texttt{Statements} (\texttt{reduction})\\
Joining theorem & \texttt{Join/Finish}, \texttt{Attach}, \texttt{Engine}, \texttt{Grow2}, \texttt{Grow}, \texttt{Main} in the join directory (\texttt{joinOn}, \texttt{join})\\
Split endpoints & \texttt{Split/BaseSeg}, \texttt{BaseGreedy}, \texttt{BaseBeta}, \texttt{BaseRange}, the forest and arithmetic modules, \texttt{Split/Bridge} and \texttt{Statements} (\texttt{split\_endpoint})\\
Finite check & \texttt{Split/Numeric}, \texttt{Split/Finite} (\texttt{tuple\_small'})\\
Surplus and small cases & \texttt{Main}, \texttt{Trace/Equality}, \texttt{Trace/EqCycle}, \texttt{Split/Neg}, \texttt{Split/Bal}, \texttt{Trace/Small} and \texttt{Trace} (\texttt{classD\_traceable})\\
Main result & \texttt{Final} (\texttt{induced\_tree}) and \texttt{Audit}\\
\hline
\end{tabular}
\end{center}

The table lists principal modules. The repository README lists
all modules, including the auxiliary files in \texttt{Join/} and
the \texttt{Trace/Small*.lean} series.

For $c\ge3$, \texttt{positive\_surplus} proves the $K$-ended conclusion
under strict Hall. For $c=1,2$, \texttt{small\_case} proves traceability.
Proposition~\ref{prop:small-ends} and the $c=1,2$ part of
Corollary~\ref{cor:fstar} have not been formalized.

The relative statement for arbitrary path covers is \texttt{joinOn}.
The wrapper \texttt{join} takes an alternating cover on the entire
vertex type. The finite argument uses four kernel reductions
(\texttt{decide +kernel}) for $3$--$15$, $16$--$23$, $24$--$27$
and $28$--$31$. The separate Python enumeration is unnecessary for
the Lean proof.

\begingroup\raggedright
In the \texttt{lean/} directory, run \texttt{lake exe cache get},
then \texttt{lake build} and \texttt{lake env lean W199/Audit.lean}.
All 15 axiom checks report only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
The proof sources use no admitted proofs, custom axioms or
\texttt{native\_decide}.\par\endgroup

\appendix
\section{Small parameters}\label{sec:A}

\begin{lemma}\label{lem:core}
In a graph satisfying (H) and (N), disjoint $K$-ended paths
covering $I$ suffice for a $K$-ended Hamiltonian path when $K$
is nonempty. If $x\in I$ sees all of $K$ and the paths instead
cover $I\setminus\{x\}$ and avoid $x$, they suffice for traceability.
In the latter case we obtain both ends in $K$ if $k\ge m+1$.
\end{lemma}
\begin{proof}
Include all unused rows as singletons. In the first case apply
Theorem~\ref{thm:join}. In the second case, if there are at least two paths,
join two through $x$ and apply the theorem on the original sets.
If there are no paths, $x$ alone spans. Suppose just one path remains.
If it contains an edge inside $K$, cut at that edge and rejoin
the two pieces through $x$. Otherwise it alternates, so it has
$m-1$ points and $k=m$ rows. In this case append $x$.
\end{proof}

Here is one useful construction. Let $X\subseteq I$ have size $t$
and suppose that for every $y\in I\setminus X$ we can choose two
rows containing $X\cup\{y\}$, all chosen rows distinct.
Make each pair and its point into a three-vertex path. If
$m-t\ge t+1$, join $t+1$ of these paths in sequence through
the points of $X$ and apply Lemma~\ref{lem:core}.

\begin{proposition}\label{prop:small}
Every graph in $\DC$ with $c=1$ or $2$ is traceable.
\end{proposition}
\begin{proposition}\label{prop:small-ends}
For $c=1,2$, under (SH) and $m\ge c+2$, every graph in $\DC$
has a $K$-ended Hamiltonian path.
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:small} and~\ref{prop:small-ends}]
All singleton rows form a clique. For equal singletons use (H)
on pairs, and for unequal ones use (N). In the sequences below
capital letters stand for indexing vertices, and subscripts
distinguish copies of one row. Whenever we cover the points by
$K$-ended paths we leave unused rows to Lemma~\ref{lem:core}.

\paragraph{At most two points.}
For $m=1$ append the singleton clique to the point.
For $m=2$, write $I=\{a,b\}$. Without a full row start at $a$,
traverse the singleton clique from an $a$-row to a $b$-row and
end at $b$. Otherwise fix a full row $U$. If distinct other rows
$A,B$ see $a,b$ respectively, use $A\,a\,U\,b\,B$. Failing that,
start with $a\,U\,b$, interchanging the points if necessary.
Any remaining rows are a single row seeing $b$ or a clique of
$b$-singletons, which can be appended. This settles $c=1$:
distance at most one forces every singleton to lie in every pair
and all rows of the same size to agree, so their union has size
at most two.

\paragraph{No triples for $c=2$.}
Now $m\ge3$. With only singleton rows use two per point, possible
by minimum degree. Otherwise the pairs intersect one another and
every singleton belongs to every pair. Either all pairs have a
common point $x$, or the pairs are the three edges of a triangle:
given $ab,ac$, a pair missing $a$ must be $bc$, and no further
type meets all three. In the common-point case apply the construction
with $X=\{x\}$, since every other point belongs to at least two
copies of its pair. For a triangle use
$a\,A\,b\,B\,c\,C$ with rows $ab,bc,ca$ respectively.
If there is an extra row, relabel so it sees $a$ and prefix it.
With no extra row this sequence already spans.

\paragraph{Three points with full rows.}
If there are two full rows $U,V$, use
$A\,a\,U\,b\,V\,c\,C$ whenever distinct remaining rows can see
distinct points $a,c$. Otherwise use $a\,U\,b\,V\,c$ and append
the remaining single row or singleton clique, choosing $c$ accordingly.
Suppose there is just one full row $U$. A triangle works as before.
If there are exactly two pair types $ab,bc$, all rows see $b$.
Use $A\,a\,U\,c\,C$ off $b$, where $A,C$ are these pairs, and
apply Lemma~\ref{lem:core}. A single pair type is impossible,
since the third point needs a second neighbour and its singleton
would be at distance three from that pair. With no pairs, take
singletons $A,B,C$ of $a,b,c$. Use $A\,a\,U\,b\,B\,C\,c$
if these are all the rows. For an extra singleton $E$ of $a$
after relabelling, use $A\,a\,E$ and $B\,b\,U\,c\,C$.

\paragraph{Triples and at least four points.}
Each smaller row lies in every triple by the distance bound.
Thus the triples cover $I$, and any two distinct types meet in
two points. Starting with $aby,abz$, any triple missing one of
$a,b$ must be $ayz$ or $byz$. If one occurs, all triples lie on
these four points. Otherwise all contain $ab$.

In the common-pair case use the construction with $X=\{a,b\}$
if there are at least three other points. With just $y,z$ take
two copies $U_1,U_2$ of $aby$ and two $V_1,V_2$ of $abz$.
Use $a\,U_1\,y\,U_2\,b\,V_1\,z\,V_2$. Any extra row sees $a$
or $b$, so interchange these names if necessary and prefix it.
Without an extra row $k=m$, excluding (SH).

For three types name them $A=xyw,B=xyz,C=xzw$. All smaller
rows are $\{x\}$. With one of each use
$w\,A\,y\,B\,z\,C\,x$ and append the singleton clique.
The three points other than $x$ violate (SH). With a repeated
type, say $A$, use $A_1\,y\,B\,z\,C\,w\,A_2$ off the universal
point $x$ and apply Lemma~\ref{lem:core}.
Finally for four types let $A,B,C,D$ omit $a,b,c,d$ respectively.
With one of each use $d\,A\,b\,C\,a\,B\,c\,D$ and note $k=m$.
With a repeated type use $A_1\,c\,B\,d\,C\,a\,D\,b\,A_2$.
This exhausts the cases.
\end{proof}

\section{Finite verification}\label{sec:B}

\begin{algorithm}\label{alg:scan}
The script runs the generator for each integer $3\le c\le31$.
For every output it checks $p=c$ and $u=0$.
\end{algorithm}
Here \texttt{//} denotes floor division, and the upper limit of a
Python range is excluded. The lower bound on $s$ for $a\ge0$
uses $(k-2s)(k-c)\le k(c-1)$. The three entries of the minimum
bound $E$ from above. We retain the second entry only for this
finite check. Testing the weaker necessary conditions suffices,
since we seek to exclude all tuples outside the equality case.
{\footnotesize
\begin{verbatim}
"""Section 6 certificate. Lemma 6.2 excludes the equality case."""
import sys


def scan(c):
    for k in range(c + 4, c*c + 1):
        a = k - 2*c
        lo = max(1, -a, (a + 1)//2)
        if a >= 0:
            lo = max(lo, (k - k*(c-1)//(k-c) + 1)//2)
        for s in range(lo, (k-c)//2 + 1):
            m, D = k-s, k-2*s
            if m < c+3:
                continue
            for p in range(c, D+1):
                j, e = p-c, k-p
                g, L = e-s, max(0, c-e)
                if g == 1:
                    continue
                if a >= 0 and (e < c or 4*e*j > a*a):
                    continue
                for q in range(max(1, 2*p-m), p):
                    v = p-q
                    u = g-v
                    if (c+1)*D < c*p + (c-2)*v:
                        continue
                    if c*p*g > p*k + 2*c*e*v:
                        continue
                    F = min(p-c*g + e*(2*v+u),
                            (c+1)*D + 2*v + 2*s*u - c*m,
                            (2*v+u)*j)
                    if F < 0 or (2*v+u)*(4*e*j-a*a) + 4*c*e*u > 4*L*F:
                        continue
                    yield k, m, p, q, v, u


if __name__ == "__main__":
    last = int(sys.argv[1]) if len(sys.argv) > 1 else 31
    if last < 31:
        raise SystemExit("The proof requires all c from 3 through 31")
    total = exceptional = 0
    for c in range(3, last+1):
        for k, m, p, q, v, u in scan(c):
            total += 1
            if p == c and u == 0:
                exceptional += 1
            else:
                raise SystemExit(
                    f"Survivor: {c=} {k=} {m=} {p=} {q=} {v=} {u=}")
    print(f"3 <= c <= {last}: {total} before the exceptional case, "
          f"{exceptional} excluded by Lemma 6.2 (Section 6), 0 survivors")
\end{verbatim}
}
The enumeration returns 272 tuples, all eliminated by
Lemma~\ref{lem:hadamard}. The count is a reproducibility check.
Only the implication in Computational Fact~\ref{fact:finite}
is needed.

\paragraph{Use of AI tools.}
Claude and OpenAI Codex assisted with the mathematical arguments,
Lean development, computational checks and drafting.

\end{document}